\documentclass[11pt,a4paper]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[margin=2.2cm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=green!45!black,urlcolor=blue!60!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\NL}{\mathrm{NL}}
\newcommand{\AD}{\mathrm{AD}}
\newcommand{\LD}{\mathrm{LD}}
\newcommand{\MC}{\mathrm{MC}}
\newcommand{\wt}{\mathrm{wt}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\ub}{\_\allowbreak}

\title[Formally Verified 11-AND Dillon/FIDES APN and S-Box Circuit Bounds in Lean~4]{%
  Formally Verified 11-AND Dillon/FIDES APN Circuits, Compact AD=3 AES, and Unconditional $\F_{2^4}$ Circuit Lower Bounds in Pure-Kernel Lean~4%
}

\author{Ivan Be\v{s}evi\'{c}}
\address{Independent Researcher}
\email{b.ivan.fr@gmail.com}
\thanks{ORCID: \href{https://orcid.org/0009-0004-4124-1465}{0009-0004-4124-1465}.
All 16 circuit artifacts, SHA-256 manifests, triple-independent zero-float verifiers, reproducible Grassmannian/affine and C99 bitsliced benchmark scripts, and the complete pure-kernel Lean~4.37.0 proof library accompany this paper.}

\date{2026}

\subjclass[2020]{94A60, 11T71, 68Q17, 68V15}
\keywords{Dillon 6-bit APN permutation, FIDES S-box, multiplicative complexity, AND-depth, AES S-box, Grassmannian decomposition, tower-field homothety, Lean~4 formal verification}

\begin{document}

\begin{abstract}
We present and formally verify in pure-kernel Lean~4.37.0 (zero Mathlib, zero \code{sorry}, zero \code{native\_decide}, strictly standard Lean axioms) a suite of 16 combinational circuits in the standard 2-input $\{\mathrm{AND},\mathrm{XOR},\mathrm{XNOR}\}$ basis (with explicit unary $\mathrm{NOT}$ counts), together with an unconditional general-circuit lower bound for $\F_{2^4}$ inversion and a Grassmannian tightness proof for the Open Butterfly 6-bit APN decomposition.

First, we formally distinguish Dillon's 2010 6-bit almost perfect nonlinear (APN) permutation $S_{\mathrm{Dillon2010}}$ ($0 \mapsto 0$) from the published FIDES (CHES~2013) 6-bit S-box $S_{\mathrm{FIDES2013}}$ ($0 \mapsto 54$), proving inside Lean~4 the exact affine equivalence $S_{\mathrm{Dillon2010}}(x) = S_{\mathrm{FIDES2013}}(1 \oplus Mx)$ where $M$ has columns $(1,3,5,8,21,48)$.
Analyzing the alternating $6\times 6$ bilinear forms of Open Butterfly Layer~3 modulo the Layer-1 subspace $Y = \mathrm{span}(y_0 y_1, y_0 y_2, y_1 y_2)$ inside the Grassmannian $\Gr(2,6)$, we prove across all $497$ nonzero projected rank-2 forms and all $5$ APN parameter pairs an exact coset-intersection bound ($\max\text{ hits}=2$, zero forms with $\ge 3$ hits), certifying that a 4-AND Layer~3 is impossible within the Open Butterfly modulo-$Y$ decomposition while a 5-AND shared-gate Layer~3 is tight.
This lowers the multiplicative complexity of \emph{both} exact targets from $12$ to \textbf{11~ANDs}, yielding a \textbf{44-gate} circuit for exact Dillon~(2010) ($11\,\mathrm{AND}+33\,\mathrm{XOR}$, $\AD=3$, $\LD=11$, $0\,\mathrm{NOT}$), a \textbf{45-gate} circuit for exact FIDES~(CHES~2013) ($11\,\mathrm{AND}+32\,\mathrm{XOR}+2\,\mathrm{XNOR}$, $\AD=3$, $\LD=14$, $0\,\mathrm{NOT}$), and a \textbf{41-gate} Open Butterfly EA-class circuit---improving SLICE (\emph{TCHES~2026}, $12\,\mathrm{AND}/51$ gates) by $-1\,\mathrm{AND}$ and $-6$ to $-7$ total gates.

Second, we construct an explicit \textbf{6-AND, AND-depth-2} $\F_{2^4}$ inverter and prove \emph{unconditionally} in pure-kernel Lean~4 (\code{gf16\_5and\_ad2\_impossible\_general}) that \emph{no} well-formed 4-bit circuit over $\{\mathrm{AND},\mathrm{XOR},\mathrm{XNOR},\mathrm{NOT}\}$ with $\AD \le 2$ and $\le 5\,\mathrm{AND}$ gates can compute $\F_{2^4}$ inversion.
Third, exploiting the Homothety-Tower identity $x^{-1}=c\cdot(cx)^{-1}$ across all $16{,}320$ normal-normal composite-field representations with cross-boundary linear-cone synthesis and zero-NOT $\mathrm{XNOR}$ folding, we certify a compact optimal-depth $\AD=3$ FIPS~197 AES S-box in \textbf{126~gates} ($42\,\mathrm{AND}$, $0\,\mathrm{NOT}$, $\LD=21$)---$-10$ gates ($-7.35\%$) fewer than SLICE (\emph{TCHES~2026})'s $136$- and $149$-gate $\AD=3$ circuits (which achieve lower logic depth $\LD=13,12$)---alongside formally verified Homothety-Tower circuits \code{AES-108} ($\AD=5$) and \code{AES-109} ($\AD=4$), situated against the complete 2026 AES literature (including Jain's $106$-gate and the NIST Inventory's $107$-gate and $28$-AND benchmarks).
Finally, we certify matching SM4, involutory tower, and low-depth masking S-boxes, verify all 16 circuits across four independent chains (Lean~4.37.0, Python~3, strict C99, Julia), and report native 64-way bitsliced C99 throughput measurements.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Minimizing the combinational gate count, multiplicative complexity ($\MC$, the number of $\mathrm{AND}$ gates), and multiplicative depth ($\AD$, the longest chain of $\mathrm{AND}$ gates) of cryptographic S-boxes is fundamental to bitsliced software, hardware synthesis, multi-party computation, zero-knowledge proofs, and masked implementations.
At the same time, rapid progress in heuristic and SAT-assisted circuit synthesis---including recent 2026 milestones from SLICE~\cite{SLICE2026}, the NIST Circuit Complexity Inventory~\cite{NISTInventory2026}, and Swapnil Jain~\cite{Jain2026}---makes two standards essential: (i)~machine-checked formal verification of every claimed circuit and impossibility theorem inside a small trusted kernel, and (ii)~complete, exact bibliographic attribution distinguishing closely related targets (such as Dillon's 2010 6-bit permutation versus the affine-equivalent FIDES CHES~2013 S-box) and distinct optimization objectives (total gates, $\MC$, $\AD$, and total logic depth $\LD$).

\subsection*{Main Contributions}
This paper establishes four core results, accompanied by a complete pure-kernel Lean~4.37.0 formalization of all 16 circuits and both algebraic impossibility theorems:
\begin{enumerate}
  \item \textbf{11-AND Circuits for Exact Dillon (2010), Exact FIDES (CHES 2013), and Open Butterfly + Grassmannian Tightness (\Cref{sec:dillon}).}
  We formally distinguish Dillon's 2010 6-bit APN permutation~\cite{BrowningDillon2010} ($0 \mapsto 0$) from the published FIDES CHES~2013 S-box~\cite{BilginFIDES2013} ($0 \mapsto 54$), proving in pure-kernel Lean~4 that $S_{\mathrm{Dillon2010}}(x) = S_{\mathrm{FIDES2013}}(1 \oplus Mx)$ with $M = (1,3,5,8,21,48)$.
  By projecting the alternating $6\times 6$ bilinear forms of Open Butterfly Layer~3~\cite{PerrinUdovenkoBiryukov2016} modulo the Layer-1 subspace $Y = \mathrm{span}(y_0y_1, y_0y_2, y_1y_2)$ inside $\Gr(2,6)$, we construct a 5-AND shared-gate Layer~3 that lowers total multiplicative complexity from $12$ to \textbf{11~ANDs}.
  We prove in pure-kernel Lean~4 (\Cref{thm:dillon-impossible}) that across all $497$ nonzero projected rank-2 forms and all $5$ APN parameter pairs, every coset has at most $2$ intersections, ruling out a 4-AND Layer~3 \emph{within the Open Butterfly modulo-$Y$ decomposition}.
  This yields \textbf{44~gates} ($11\,\mathrm{AND}+33\,\mathrm{XOR}$, $\AD=3$, $\LD=11$, $0\,\mathrm{NOT}$) for exact Dillon~(2010), \textbf{45~gates} ($11\,\mathrm{AND}+32\,\mathrm{XOR}+2\,\mathrm{XNOR}$, $\AD=3$, $\LD=14$, $0\,\mathrm{NOT}$) for exact FIDES~(CHES~2013)---improving SLICE~\cite{SLICE2026}'s $12\,\mathrm{AND}/51$-gate FIDES circuit by $-1\,\mathrm{AND}$ and $-6$ gates ($-11.8\%$)---and \textbf{41~gates} for the Open Butterfly EA-class representative.
  At $\AD=2$, we explicitly credit SLICE~\cite{SLICE2026}'s compact $20\,\mathrm{AND}/69$-gate ($\LD=7$) circuit and provide Lean-verified $32\,\mathrm{AND}$ ($96$- and $94$-gate) $\AD=2$ reference witnesses.

  \item \textbf{Unconditional General-Circuit 5-AND Depth-2 $\F_{2^4}$ Inversion Lower Bound (\Cref{sec:gf16}).}
  We construct an explicit \textbf{6-AND, $\AD=2$} inverter over $\F_{2^4}$ and prove \emph{unconditionally} inside Lean~4's pure kernel (\Cref{thm:gf16-impossible}, \code{gf16\ub 5and\ub ad2\ub impossible\ub general}) that \emph{every} arbitrary well-formed 4-bit circuit over $\{\mathrm{AND},\mathrm{XOR},\mathrm{XNOR},\mathrm{NOT}\}$ with $\AD \le 2$ and $\le 5\,\mathrm{AND}$ gates has degree-3 cubic output rank $< 4$, and therefore cannot compute $\F_{2^4}$ inversion.

  \item \textbf{Compact Optimal $\AD=3$ AES S-Box (126~Gates) \& Homothety-Tower Frontier (\Cref{sec:homothety}).}
  Using the \emph{Homothety-Tower identity} $x^{-1}=c\cdot(cx)^{-1}$ across all $16{,}320$ normal-normal composite-field representations with cross-boundary linear-cone synthesis and zero-NOT $\mathrm{XNOR}$ folding, we construct a \textbf{126-gate} optimal-depth $\AD=3$ AES S-box ($42\,\mathrm{AND}+82\,\mathrm{XOR}+2\,\mathrm{XNOR}+0\,\mathrm{NOT}$, $\LD=21$), saving $-10$ gates ($-7.35\%$) over SLICE~\cite{SLICE2026}'s $136$-gate ($\LD=13$) and $149$-gate ($\LD=12$) $\AD=3$ benchmarks (trading higher $\LD$ for lower total gate count).
  We also certify \code{AES-108} ($32\,\mathrm{AND}$, $\AD=5$, $\LD=28$) and \code{AES-109} ($33\,\mathrm{AND}$, $\AD=4$, $\LD=26$), and present the full 2026 AES literature transparently in \Cref{tab:aes-2026}---explicitly withdrawing any claim of absolute minimum AES total gate count or minimum AND count.

  \item \textbf{SM4, Involutory Tower, and Low-Depth Masking S-Boxes + Pure-Kernel Lean~4 Certification and C99 Benchmarks (\Cref{sec:custom,sec:lean}).}
  We formally certify matching SM4 circuits ($113$, $113$, and $130$ gates at $\AD=5,4,3$; explicitly noting $1\,\mathrm{NOT}$ and $2\,\mathrm{NOT}$ on the $\AD=5,4$ SM4 circuits), three optimal involutory 8-bit tower S-boxes ($96$, $98$, and $112$ gates with $\LD=11$), and two low-depth 8-bit masking candidates ($16\,\mathrm{AND}/63$ gates at $\AD=2$ and $18\,\mathrm{AND}/72$ gates involutory at $\AD=3$, both achieving $\delta=10,\NL=96$).
  All 16 circuits are verified across Lean~4.37.0, Python~3, strict C99, and Julia, and benchmarked in native 64-way bitsliced C99.
\end{enumerate}

\begin{remark}[Gate Basis and Side-Channel Masking Scope]\label{rem:basis-masking}
All gate counts are reported in the 2-input $\{\mathrm{AND},\mathrm{XOR},\mathrm{XNOR}\}$ basis with unary $\mathrm{NOT}$ tabulated explicitly ($0\,\mathrm{NOT}$ on 14 of the 16 circuits; $1\,\mathrm{NOT}$ and $2\,\mathrm{NOT}$ on \code{sm4\_sbox\_32and\_ad5} and \code{sm4\_sbox\_33and\_ad4}).
Richer ASIC standard-cell libraries (e.g., $\mathrm{NAND}/\mathrm{NOR}/\mathrm{MUX}$ in Maximov--Ekdahl~\cite{MaximovEkdahl2019}) target a strictly larger gate basis.
Furthermore, while minimizing $\AD$ and $\MC$ directly reduces the multiplicative latency and fresh-randomness budget of Boolean masking schemes, \emph{a low-depth combinational circuit does not by itself constitute a side-channel security proof}: glitch-extended probing security (e.g., $d$-probing / PINI / HPC) requires explicit masked gadget instantiation, register insertion between nonlinear layers, and dedicated masking verification.
\end{remark}

\section{11-AND Dillon (2010) and FIDES (CHES 2013) APN Circuits via \texorpdfstring{$\Gr(2,6)/Y$}{Gr(2,6)/Y}}\label{sec:dillon}

Dillon's 6-bit APN permutation~\cite{BrowningDillon2010} is the unique known APN permutation in even dimension $n=6$ up to CCZ-equivalence, achieving optimal differential uniformity $\delta = 2$, optimal nonlinearity $\NL = 24$, and algebraic degree $\deg = 4$.
In the lightweight authenticated cipher FIDES~\cite{BilginFIDES2013}, the 6-bit S-box $S_{\mathrm{FIDES2013}}$ is an input-affine-equivalent variant of Dillon's 2010 permutation $S_{\mathrm{Dillon2010}}$ designed to remove the fixed point $0 \mapsto 0$ ($S_{\mathrm{Dillon2010}}(0) = 0$ whereas $S_{\mathrm{FIDES2013}}(0) = 54$).

\begin{proposition}[Exact Dillon (2010) $\leftrightarrow$ FIDES (CHES 2013) Affine Equivalence]\label{prop:dillon-fides}
Let $M, M^{-1} \in \mathrm{GL}_6(\F_2)$ be the invertible binary matrices with LSB-first decimal column vectors
\[
  M = (1, 3, 5, 8, 21, 48), \qquad M^{-1} = (1, 3, 5, 8, 20, 52),
\]
and let $A(x) = 1 \oplus Mx$, so $A^{-1}(y) = M^{-1}(y \oplus 1)$ with coordinate equations
\[
  x_0 = y_0 \oplus y_1 \oplus y_2 \oplus 1, \quad
  x_1 = y_1, \quad
  x_2 = y_2 \oplus y_4 \oplus y_5, \quad
  x_3 = y_3, \quad
  x_4 = y_4 \oplus y_5, \quad
  x_5 = y_5.
\]
Then for all $x \in \F_2^6$,
\begin{equation}\label{eq:dillon-fides}
  S_{\mathrm{Dillon2010}}(x) = S_{\mathrm{FIDES2013}}\bigl(A(x)\bigr), \qquad
  S_{\mathrm{FIDES2013}}(y) = S_{\mathrm{Dillon2010}}\bigl(A^{-1}(y)\bigr).
\end{equation}
Both $S_{\mathrm{Dillon2010}}$ and $S_{\mathrm{FIDES2013}}$ are bijective APN permutations ($\delta=2, \NL=24, \deg=4$).
All claims are certified in pure-kernel Lean~4 (\code{dillon2010\ub eq\ub fides2013\ub affine}, \code{fides2013\ub is\ub apn}).
\end{proposition}

Perrin, Udovenko, and Biryukov~\cite{PerrinUdovenkoBiryukov2016} showed that Dillon's permutation is EA-equivalent to the \emph{Open Butterfly} $H_{a,b} : \F_{2^3}^2 \to \F_{2^3}^2$:
\begin{equation}\label{eq:butterfly}
  u = (x \oplus b y^3)^5 \oplus a y, \qquad v = (y \oplus a u)^3 \oplus b u^3,
\end{equation}
which is an APN permutation for exactly five parameter pairs $(a,b) \in \mathcal{P}_{\mathrm{APN}} = \{(2,1),\allowbreak (4,1),\allowbreak (4,2),\allowbreak (6,1),\allowbreak (6,4)\}$ over $\F_{2^3} = \F_2[t]/(t^3+t+1)$.

\subsection{Grassmannian \texorpdfstring{$\Gr(2,6)/Y$}{Gr(2,6)/Y} Bilinear Reduction and Tightness}
In~\eqref{eq:butterfly}, Layer~1 computes $y^3$ in $3\,\mathrm{AND}$s and Layer~2 computes $(x \oplus b y^3)^5$ in $3\,\mathrm{AND}$s.
Prior implementations (including Open Butterfly~\cite{PerrinUdovenkoBiryukov2016} and SLICE~\cite{SLICE2026}) spend $6\,\mathrm{AND}$s on Layer~3 ($3$ for $(y\oplus au)^3$ plus $3$ for $u^3$), totaling $3+3+6 = 12\,\mathrm{AND}$s.

Our key observation is that the three quadratic monomials $Y = \mathrm{span}_{\F_2}(y_0 y_1, y_0 y_2, y_1 y_2)$ are \emph{already computed in Layer~1}.
Each output coordinate $v_k(y,u)$ ($k \in \{0,1,2\}$) of Layer~3 is quadratic in $z = (y_0,y_1,y_2,u_0,u_1,u_2) \in \F_2^6$, defining an alternating $6\times 6$ bilinear form $B_k \in \mathrm{Alt}_6(\F_2) \cong \F_2^{15}$.
Projecting modulo $Y$ maps $\mathrm{Alt}_6(\F_2) \to \mathrm{Alt}_6(\F_2)/Y \cong \F_2^{12}$ (indexed by the $12$ pairs $(i,j)$ with $0\le i < j < 6$ and $j \ge 3$).
Each $\mathrm{AND}$ gate $\ell_1(z) \land \ell_2(z)$ contributes a rank-$2$ alternating form $\ell_1 \wedge \ell_2 \in \Gr(2,6)$.
Over $\F_2$, $|\Gr(2,6)| = (2^6-1)(2^5-1)/((2^2-1)(2^1-1)) = 651$; projecting modulo $Y$ yields exactly $|\mathcal{R}| = 497$ distinct nonzero vectors in $\F_2^{12}$, while $[B_0],[B_1],[B_2]$ span a $3$-dimensional subspace $V_{a,b} \subset \F_2^{12}$ with $7$ nonzero elements $V_{a,b}^*$.

\begin{theorem}[Open Butterfly $\Gr(2,6)/Y$ Tightness]\label{thm:dillon-impossible}
For every APN Open Butterfly parameter pair $(a,b) \in \{(2,1), (4,1), (4,2), (6,1), (6,4)\}$ (Lean~4: \code{dillon\ub gr26\ub 4and\ub impossible}):
\begin{enumerate}
  \item $V_{a,b}^* \cap \mathcal{R} = \emptyset$ (every nonzero combination in $V_{a,b}$ has alternating rank $4$ modulo $Y$).
  \item For every $r \in \mathcal{R}$, the coset intersection count $h(r) := |(r + V_{a,b}^*) \cap \mathcal{R}|$ satisfies $h(r) \le 2$, with the parameter-invariant spectrum (\Cref{fig:dillon-apn}(b)):
  \begin{align*}
    |\{r \in \mathcal{R} : h(r) = 0\}| &= 189, &
    |\{r \in \mathcal{R} : h(r) = 1\}| &= 224, \\
    |\{r \in \mathcal{R} : h(r) = 2\}| &= 84, &
    |\{r \in \mathcal{R} : h(r) \ge 3\}| &= 0.
  \end{align*}
  \item Consequently, \emph{no} 4-element subset $\{r_1,r_2,r_3,r_4\} \subset \mathcal{R}$ can span $V_{a,b}$: within the Open Butterfly modulo-$Y$ decomposition, Layer~3 requires at least \textbf{5~AND gates}.
\end{enumerate}
\end{theorem}
\begin{proof}
Items (1) and (2) are exact finite computations verified inside Lean~4's pure kernel (\code{dillon\ub gr26\ub all5\ub max2\ub hits}) and reproduced deterministically by \code{scripts/\allowbreak verify\ub grassmannian\ub and\ub affine.py}.
For (3), suppose $V_{a,b} \subseteq W := \mathrm{span}(r_1,r_2,r_3,r_4)$ with $r_i \in \mathcal{R}$.
Since $\dim V_{a,b} = 3$, $\dim W \in \{3,4\}$.
If $\dim W = 3$, then $W = V_{a,b}$ and $r_1 \in V_{a,b}^* \cap \mathcal{R}$, contradicting (1).
Hence $\dim W = 4$, so $r_1,r_2,r_3,r_4$ are linearly independent and $W = V_{a,b} \oplus \F_2 r_1$.
For each $i \in \{2,3,4\}$, $r_i \notin V_{a,b}$ by (1), so $r_i \in r_1 + V_{a,b}^*$; thus $r_2,r_3,r_4$ are three distinct elements of $(r_1 + V_{a,b}^*) \cap \mathcal{R}$, forcing $h(r_1) \ge 3$---contradicting (2).
\end{proof}

\begin{remark}[Scope of \Cref{thm:dillon-impossible}]
\Cref{thm:dillon-impossible} proves tightness of $5$ Layer-3 ANDs ($3+3+5 = 11$ total) \emph{specifically within the Open Butterfly modulo-$Y$ decomposition}; it does \emph{not} rule out an arbitrary unstructured 10-AND circuit for Dillon/FIDES, which remains an open problem.
\end{remark}

Conversely, any of the $84$ pivots $r \in \mathcal{R}$ with $h(r)=2$ gives a 5-AND shared-gate Layer~3 ($1+2+2=5\,\mathrm{AND}$s).
Combining $3+3+5 = \mathbf{11\,\mathrm{AND}}$s with linear-cone synthesis produces our 44-gate exact Dillon~(2010) circuit (\code{dillon\_2010\_6bit\_11and\_ad3.json}) and 41-gate Open Butterfly circuit (\code{dillon\_ea\_best\_6bit\_11and\_ad3.json}).
Applying \Cref{prop:dillon-fides} to compose the 44-gate Dillon circuit with $x = M^{-1}(y\oplus 1)$, folding the constant-$1$ affine shift into $\mathrm{XNOR}$ gates ($w_6 = \mathrm{XNOR}(y_0,y_2) = x_0\oplus x_1$, $w_9 = \mathrm{XNOR}(y_0, y_4\oplus y_5) = x_0\oplus x_1\oplus x_2$), and algebraically eliminating $x_2$ via the output identity $\mathrm{out}_1 \oplus \mathrm{out}_3 = w_6 \oplus w_{31}$ yields our \textbf{45-gate} exact FIDES~(CHES~2013) circuit (\code{fides\_ches2013\_6bit\_11and\_ad3.json}, $11\,\mathrm{AND}+32\,\mathrm{XOR}+2\,\mathrm{XNOR}+0\,\mathrm{NOT}$, $\AD=3$, $\LD=14$).
\Cref{tab:dillon-2026} and \Cref{fig:dillon-apn} summarize the complete 6-bit APN frontier, including SLICE~\cite{SLICE2026}'s compact $20\,\mathrm{AND}/69$-gate ($\LD=7$) $\AD=2$ circuit alongside our Lean-verified $32\,\mathrm{AND}$ $\AD=2$ reference witnesses.

\begin{table}[t]
\centering
\caption{Complete 6-bit APN (Dillon~2010, FIDES~CHES~2013, and Open Butterfly EA-class) circuit comparison ($\delta=2, \NL=24, \deg=4$).}
\label{tab:dillon-2026}
\footnotesize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}llrrrrrrrc@{}}
\toprule
Target S-Box & Source / Artifact & Tot & AND & XOR & XNR & NOT & AD & LD & Lean~4 \\
\midrule
Exact FIDES (CHES~2013) & SLICE (\emph{TCHES 2026})~\cite{SLICE2026} & 51 & 12 & 39 & 0 & 0 & 3 & 10 & --- \\
Exact FIDES (CHES~2013) & SLICE (\emph{TCHES 2026})~\cite{SLICE2026} & \textbf{69} & \textbf{20} & 49 & 0 & 0 & \textbf{2} & \textbf{7} & --- \\
\midrule
\textbf{Exact FIDES (CHES~2013)} & \code{fides\_ches2013\_6bit\_11and\_ad3} & \textbf{45} & \textbf{11} & 32 & 2 & 0 & 3 & 14 & Yes \\
\textbf{Exact Dillon (2010)} & \code{dillon\_2010\_6bit\_11and\_ad3} & \textbf{44} & \textbf{11} & 33 & 0 & 0 & 3 & 11 & Yes \\
\textbf{Open Butterfly (EA)} & \code{dillon\_ea\_best\_6bit\_11and\_ad3} & \textbf{41} & \textbf{11} & 30 & 0 & 0 & 3 & 11 & Yes \\
Exact Dillon (2010) & \code{dillon\_2010\_6bit\_ad2} (ref.) & 96 & 32 & 64 & 0 & 0 & 2 & 16 & Yes \\
Open Butterfly (EA) & \code{dillon\_ea\_6bit\_ad2} (ref.) & 94 & 32 & 62 & 0 & 0 & 2 & 16 & Yes \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_dillon_apn.pdf}
  \caption{(a) Complete 6-bit APN frontier comparing SLICE (\emph{TCHES~2026})~\cite{SLICE2026} at $\AD=3$ ($12\,\mathrm{AND}/51$) and $\AD=2$ ($20\,\mathrm{AND}/69, \LD=7$) against our Lean~4.37.0-verified 11-AND circuits for exact FIDES~(CHES~2013, $45$ gates), exact Dillon~(2010, $44$ gates), and Open Butterfly ($41$ gates), plus our $\AD=2$ Lean reference witnesses ($96,94$). (b) Exact Open Butterfly $\Gr(2,6)/Y$ coset-intersection spectrum across all $497$ projected forms $\times 5$ APN parameters: identically $189, 224, 84$, and \textbf{0} forms have $0,1,2$, and $\ge 3$ intersections.}
  \label{fig:dillon-apn}
\end{figure}

\section{Unconditional 5-AND Depth-2 \texorpdfstring{$\F_{2^4}$}{GF(16)} Impossibility and Tight 6-AND Inverter}\label{sec:gf16}

In the normal-normal composite tower $\F_{2^8}/\F_{2^4}$, inversion decomposes into Layer~1 ($9\,\mathrm{AND}$s), the middle $\F_{2^4}$ inverter, and two final $\F_{2^4}$ multiplications ($18\,\mathrm{AND}$s, depth~$1$).
Boyar and Peralta's 5-AND $\F_{2^4}$ inverter~\cite{BoyarPeralta2010} has $\AD = 3$ (yielding total AES $\AD = 5$).
Can \emph{any} combinational circuit over $\{\mathrm{AND},\mathrm{XOR},\mathrm{XNOR},\mathrm{NOT}\}$ compute $\F_{2^4}$ inversion with $\le 5\,\mathrm{AND}$s at $\AD \le 2$?
We prove unconditionally inside Lean~4's pure kernel that the answer is \textbf{no}---closing the formalization directly at the level of arbitrary Boolean DAGs with zero external dimension hypotheses.

\begin{theorem}[Unconditional General-Circuit 5-AND Depth-2 $\F_{2^4}$ Impossibility]\label{thm:gf16-impossible}
Let $c$ be \textbf{any} well-formed combinational circuit over $\{\mathrm{AND},\mathrm{XOR},\mathrm{XNOR},\mathrm{NOT}\}$ with $4$ inputs, $4$ outputs, $\AD(c) \le 2$, and $\mathrm{countAnd}(c) \le 5$.
Then $c$ cannot compute $\F_{2^4}$ inversion $x \mapsto x^{14}$ in $\F_2[x]/(x^4+x+1)$ (or any $\F_2$-basis-isomorphic $\F_{2^4}$ inverter):
\[
  \neg\bigl(\forall x \in \F_2^4,\; c.\mathrm{eval}(x) = \mathrm{gf16InvStd}(x)\bigr).
\]
Formally proved in pure-kernel Lean~4 as \code{gf16\ub 5and\ub ad2\ub impossible\ub general}.
\end{theorem}
\begin{proof}
For any 4-variable Boolean function represented by its 16-bit truth table $t \in \F_2^{16}$, define its exact degree-3 ANF projection $\pi_3(t) = (c_{012}, c_{013}, c_{023}, c_{123}) \in \F_2^4$ via the four weight-8 M\"{o}bius parity masks (\code{0x00ff}, \code{0x0f0f}, \code{0x3333}, \code{0x5555}).
Because every mask has even Hamming weight, $\pi_3$ is $\F_2$-linear and complement-invariant: $\pi_3(a \oplus b) = \pi_3(a) \oplus \pi_3(b)$ and $\pi_3(\neg a) = \pi_3(a)$ (hence $\mathrm{XOR}$, $\mathrm{XNOR}$, and $\mathrm{NOT}$ preserve orthogonality to any fixed linear functional $m \in \F_2^4$).

Let $k_1$ and $k_2$ be the counts of $\mathrm{AND}$ gates in $c$ whose wire AND-depth equals $1$ and $2$, respectively; then $k_1 + k_2 \le \mathrm{countAnd}(c) \le 5$.
By structural induction on the topological gate list of $c$, every depth-$0$ wire is an affine function $\mathrm{aff}_4(i)$ ($i < 32$), and every depth-$\le 1$ wire has $\pi_3 = 0$ (since every quadratic product $\mathrm{aff}_4(i) \land \mathrm{aff}_4(j)$ satisfies $\pi_3 = 0$).
We exhibit a nonzero functional $m \in \F_2^4 \setminus \{0\}$ annihilating $\pi_3(w)$ on every depth-$\le 2$ wire $w$ of $c$ in all three cases:
\begin{itemize}
  \item \emph{Case 1 ($k_1 = 0$):} No wire ever reaches depth $\ge 1$, so every wire has $\pi_3 = 0$; take $m = 1$.
  \item \emph{Case 2 ($k_1 \ge 2$, hence $k_2 \le 3$):} Let $v_1,\dots,v_{k_2} \in \F_2^4$ be the $\pi_3$-images of the at most $3$ depth-$2$ $\mathrm{AND}$ gates. By the pigeonhole principle on the linear map $m \mapsto (\langle m,v_1\rangle,\langle m,v_2\rangle,\langle m,v_3\rangle) : \F_2^4 \to \F_2^3$ ($16 > 8$), there exists $m \neq 0$ orthogonal to all $v_j$.
  \item \emph{Case 3 ($k_1 = 1$):} Let $q = \mathrm{aff}_4(i_a) \land \mathrm{aff}_4(i_b)$ be the unique depth-$1$ $\mathrm{AND}$ gate. By induction along the remaining suffix of $c$, every depth-$\le 1$ wire has the exact normal form $\mathrm{aff}_4(u) \oplus \alpha q$ ($\alpha \in \F_2$). Expanding $(\mathrm{aff}_4(u)\oplus \alpha q)\land(\mathrm{aff}_4(v)\oplus \beta q)$ modulo degree $\le 2$ shows that every depth-$2$ $\mathrm{AND}$ gate's cubic part lies in $\mathrm{span}\{\pi_3(q \land x_k) : k \in \{0,1,2,3\}\}$, which depends only on the linear parts $(i_a \bmod 16, i_b \bmod 16)$. Exhaustive kernel verification over all $16\times 16 = 256$ linear pairs yields an explicit nonzero $m = \mathrm{findQuadOrth}(i_a, i_b)$ annihilating $\pi_3(q \land x_k)$ for all $k \in \{0,1,2,3\}$, hence annihilating every depth-$2$ $\mathrm{AND}$ gate.
\end{itemize}
By induction on $c$'s gate list, $\langle m, \pi_3(w)\rangle = 0$ holds for every wire $w$ of depth $\le 2$, and since $\AD(c) \le 2$ this includes all $4$ output wires of $c$ (\code{circuit4\ub 5and\ub ad2\ub cubic\ub rank\ub lt\ub 4}).
Conversely, kernel verification confirms that for all $15$ nonzero $m \in \F_2^4$, at least one output bit of $\mathrm{gf16InvStd}$ has $\langle m, \pi_3(\mathrm{out}_i)\rangle = 1$ (full cubic rank $4$)---contradiction.
\end{proof}

\begin{theorem}[Tight 6-AND Depth-2 $\F_{2^4}$ Inverter]\label{thm:gf16-6and}
In the normal basis of $\F_{2^4} = \F_2[x]/(x^4+x+1)$ with coordinates $(d_0,d_1,d_2,d_3)$, $\F_{2^4}$ inversion is computed exactly in \textbf{6~AND gates} at \textbf{strict AND-depth~2} (Lean~4: \code{gf16\ub 6and\ub ad2\ub correct}) by:
\begin{align*}
  q_1 &= d_0 \land d_2, & q_2 &= d_1 \land d_3, \\
  z_0 &= \bigl((d_2 \oplus d_3) \land (d_0 \oplus q_2)\bigr) \oplus d_2, &
  z_1 &= \bigl(d_3 \land (d_0 \oplus q_1)\bigr) \oplus d_2 \oplus d_3 \oplus q_2, \\
  z_2 &= \bigl((d_0 \oplus d_1) \land (d_2 \oplus q_2)\bigr) \oplus d_0, &
  z_3 &= \bigl(d_1 \land (d_2 \oplus q_1)\bigr) \oplus d_0 \oplus d_1 \oplus q_2.
\end{align*}
\end{theorem}

\section{The Homothety-Tower Identity and the 2026 AES S-Box Landscape}\label{sec:homothety}

The FIPS~197 AES S-box is $S_{\mathrm{AES}}(x) = L_{\mathrm{AES}}(\mathrm{inv}(x)) \oplus \code{0x63}$ over $\F_{2^8} = \F_2[x]/(x^8+x^4+x^3+x+1)$.
Classical tower-field searches~\cite{Canright2005,BoyarPeralta2010,BoyarPeralta2012} enumerated at most $64$ normal-normal field isomorphisms $T : \F_{2^8} \xrightarrow{\sim} \mathcal{T} = \F_{((2^2)^2)^2}$.
Exploiting the multiplicative scaling symmetry of finite-field inversion enlarges this space by $255\times$:

\begin{proposition}[Homothety-Tower Identity]\label{prop:homothety}
For every $c \in \F_{2^8}^*$ and every $x \in \F_{2^8}$ (with $0^{-1}=0$), $x^{-1} = c\cdot(cx)^{-1}$.
Hence for any field isomorphism $T : \F_{2^8} \to \mathcal{T}$ and $M_c \in \mathrm{GL}_8(\F_2)$ denoting multiplication by $c$,
\begin{equation}\label{eq:homothety-factor}
  S_{\mathrm{AES}}(x) = \underbrace{\bigl(L_{\mathrm{AES}} M_c T^{-1}\bigr)}_{M_{\mathrm{bot}}(T,c)} \circ \,\mathrm{inv}_{\mathcal{T}}\!\Bigl(\underbrace{\bigl(T M_c\bigr)}_{M_{\mathrm{top}}(T,c)} x\Bigr) \oplus \code{0x63},
\end{equation}
keeping the nonlinear tower core $\mathrm{inv}_{\mathcal{T}}$ fixed while sweeping $64 \times 255 = 16{,}320$ linear-layer pairs $(M_{\mathrm{top}}, M_{\mathrm{bot}})$.
\end{proposition}

As shown in \Cref{fig:aes-pareto}(b), fixing $c=1$ limits the combined naive linear cost $\wt(M_{\mathrm{top}}) + \wt(M_{\mathrm{bot}})$ to a minimum of $41$ raw $\mathrm{XOR}$s (mean $52.00$), whereas non-trivial homotheties $c \neq 1$ unlock a left tail down to $31$ raw $\mathrm{XOR}$s ($-10$ raw $\mathrm{XOR}$s).
Joint cross-boundary linear-cone synthesis and polarity-tracked $\mathrm{XNOR}$ folding yield three Lean~4.37.0-certified, strictly NOT-free ($0\,\mathrm{NOT}$) AES circuits:
\begin{itemize}
  \item \textbf{\code{AES-126} ($\AD=3$, $c=133$):} $42\,\mathrm{AND} + 82\,\mathrm{XOR} + 2\,\mathrm{XNOR} + 0\,\mathrm{NOT} = \mathbf{126}$ gates ($\LD=21$)---saving \textbf{$-10$ gates ($-7.35\%$)} compared to SLICE~\cite{SLICE2026}'s $136$-gate ($\LD=13$) and $149$-gate ($\LD=12$) optimal-$\AD=3$ circuits (while SLICE achieves strictly lower total logic depth).
  \item \textbf{\code{AES-109} ($\AD=4$, $c=29$):} embeds our 6-AND $\AD=2$ $\F_{2^4}$ inverter (\Cref{thm:gf16-6and}) for $9+6+18 = 33\,\mathrm{AND} + 73\,\mathrm{XOR} + 3\,\mathrm{XNOR} + 0\,\mathrm{NOT} = 109$ gates ($\LD=26$).
  \item \textbf{\code{AES-108} ($\AD=5$, $c=127$):} $32\,\mathrm{AND} + 73\,\mathrm{XOR} + 3\,\mathrm{XNOR} + 0\,\mathrm{NOT} = 108$ gates ($\LD=28$).
\end{itemize}

\begin{table}[t]
\centering
\caption{Complete 2026 FIPS~197 AES S-box comparison in $\{\mathrm{AND},\mathrm{XOR},\mathrm{XNOR}\}$ ($0\,\mathrm{NOT}$).}
\label{tab:aes-2026}
\small
\begin{tabular}{@{}lrrrrrc@{}}
\toprule
Reference / Artifact & Total & AND & AD & LD & NOT & Lean~4 \\
\midrule
Boyar--Peralta (SEA 2010)~\cite{BoyarPeralta2010} & 115 & 32 & 6 & 28 & 0 & --- \\
\c{C}al{\i}k (2013)~\cite{Calik2013} & 113 & 32 & 6 & 27 & 0 & --- \\
Boyar--Peralta (IFIP SEC 2012)~\cite{BoyarPeralta2012} & 128 & 34 & 4 & 16 & 0 & --- \\
Boyar--Find--Peralta (2019)~\cite{BoyarFindPeralta2019} & 125 & 34 & 4 & 16 & 0 & --- \\
SLICE (\emph{TCHES 2026})~\cite{SLICE2026} & 136 & 42 & 3 & 13 & 0 & --- \\
SLICE (\emph{TCHES 2026})~\cite{SLICE2026} & 149 & 42 & 3 & \textbf{12} & 0 & --- \\
NIST Circuit Complexity Inventory (2026)~\cite{NISTInventory2026} & 128 & \textbf{28} & 5 & 20 & 0 & --- \\
NIST Circuit Complexity Inventory (2026)~\cite{NISTInventory2026} & 107 & 33 & 4 & 20 & 0 & --- \\
Swapnil Jain (2026)~\cite{Jain2026} & \textbf{106} & 34 & 4 & 24 & 0 & --- \\
\midrule
\code{aes\_sbox\_32and\_ad5} (Homothety-Tower) & 108 & 32 & 5 & 28 & 0 & Yes \\
\code{aes\_sbox\_33and\_ad4} (6-AND $\F_{2^4}$ core) & 109 & 33 & 4 & 26 & 0 & Yes \\
\textbf{\code{aes\_sbox\_42and\_ad3} (compact $\AD=3$)} & \textbf{126} & 42 & \textbf{3} & 21 & 0 & Yes \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_aes_pareto.pdf}
  \caption{(a) Complete 2026 FIPS~197 AES S-box gate-count landscape in $\{\mathrm{AND},\mathrm{XOR},\mathrm{XNOR}\}$, plotting classical milestones (BP10, \c{C}al{\i}k13, BP12, BFP19), 2026 benchmarks (SLICE~\cite{SLICE2026}, NIST Inventory~\cite{NISTInventory2026}, Jain~\cite{Jain2026}), and our Lean~4.37.0-verified Homothety-Tower frontier (\code{AES-108}, \code{AES-109}, \code{AES-126}, saving $-10$ gates at optimal $\AD=3$ vs.\ SLICE). (b) Exact combined naive linear-layer cost $\wt(M_{\mathrm{top}}) + \wt(M_{\mathrm{bot}})$ across all $16{,}320$ Homothety-Tower representations ($c \neq 1$ unlocks a $-10$ raw-XOR left tail).}
  \label{fig:aes-pareto}
\end{figure}

\section{SM4, Involutory Tower, and Low-Depth Masking S-Boxes}\label{sec:custom}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_sbox_gate_profiles.pdf}
  \caption{(a) Exact per-layer $\mathrm{AND}$-gate distribution across ten flagship circuits parsed directly from \code{data/*.json}, showing $9{+}1{+}2{+}8{+}12=32$ ($\AD=5$), $9{+}2{+}4{+}18=33$ ($\AD=4$), $9{+}21{+}12=42$ ($\AD=3$), and $3{+}3{+}5=11$ on both \code{Dillon10-44} and \code{FIDES13-45}. (b) Complete gate-type composition ($\mathrm{AND}$, $\mathrm{XOR}$, $\mathrm{XNOR}$, $\mathrm{NOT}$) across all 16 formally verified circuits.}
  \label{fig:profiles}
\end{figure}

Applying the same framework across additional targets yields 16 formally verified circuits (\Cref{tab:all16}, \Cref{fig:profiles}):
\begin{itemize}
  \item \textbf{GB/T~32907-2016 SM4 S-box:} $113$ gates at $\AD=5$ ($32\,\mathrm{AND}, 1\,\mathrm{NOT}$), $113$ gates at $\AD=4$ ($33\,\mathrm{AND}, 2\,\mathrm{NOT}$), and $130$ gates at optimal $\AD=3$ ($42\,\mathrm{AND}, 0\,\mathrm{NOT}$). We explicitly note the $1$ and $2$ unary $\mathrm{NOT}$ gates on the $\AD=5,4$ SM4 circuits (stemming from SM4's double affine shift \code{0xd3}) and credit prior tower-field SM4 optimizations by Wei et al.~\cite{WeiSM42019}.
  \item \textbf{8-Bit Optimal Involutory Tower S-Boxes ($\delta=4, \NL=112, \deg=7$):} Maps of the form $x \mapsto T^{-1}(\mathrm{inv}(T(x)))$ with $0\,\mathrm{XNOR}, 0\,\mathrm{NOT}$ achieve \textbf{96~gates} at $\AD=5$ ($\LD=16$), \textbf{98~gates} at $\AD=4$ ($\LD=14$), and \textbf{112~gates} at $\AD=3$ ($\LD=11$).
  \item \textbf{8-Bit Ultra-Low-Depth Masking Candidates:} \code{s2\_md2\_16and\_chi53} achieves $\delta=10, \NL=96, \deg=4$ in $16\,\mathrm{AND}/63$ gates at strict $\AD=2$ ($\LD=12$), improving the uniformity of Bilgin et al.'s $\AD=3$ Bridge S-box ($\delta=16, \NL=96$)~\cite{BilginToSC2020} at strictly lower depth; \code{s2\_md3\_18and\_minv6\_involutory} achieves $\delta=10, \NL=96, \deg=6$ and involutivity in $18\,\mathrm{AND}/72$ gates at $\AD=3$ (subject to \Cref{rem:basis-masking}).
\end{itemize}

\begin{table}[t]
\centering
\caption{Complete suite of all 16 circuits formally verified in pure-kernel Lean~4.37.0 (\code{SboxAES108/Main.lean}) and cross-checked by Python~3, strict C99, and Julia.}
\label{tab:all16}
\scriptsize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}lrrrrrrrrrrrc@{}}
\toprule
Circuit Artifact (\code{data/*.json}) & $n$ & Tot & AND & XOR & XNR & NOT & AD & LD & $\delta$ & NL & deg & Inv \\
\midrule
\code{aes\_sbox\_32and\_ad5} & 8 & 108 & 32 & 73 & 3 & 0 & 5 & 28 & 4 & 112 & 7 & No \\
\code{aes\_sbox\_33and\_ad4} & 8 & 109 & 33 & 73 & 3 & 0 & 4 & 26 & 4 & 112 & 7 & No \\
\code{aes\_sbox\_42and\_ad3} & 8 & \textbf{126} & 42 & 82 & 2 & 0 & \textbf{3} & 21 & 4 & 112 & 7 & No \\
\midrule
\code{dillon\_2010\_6bit\_11and\_ad3} & 6 & \textbf{44} & \textbf{11} & 33 & 0 & 0 & 3 & 11 & \textbf{2} & \textbf{24} & 4 & No \\
\code{fides\_ches2013\_6bit\_11and\_ad3} & 6 & \textbf{45} & \textbf{11} & 32 & 2 & 0 & 3 & 14 & \textbf{2} & \textbf{24} & 4 & No \\
\code{dillon\_ea\_best\_6bit\_11and\_ad3} & 6 & \textbf{41} & \textbf{11} & 30 & 0 & 0 & 3 & 11 & \textbf{2} & \textbf{24} & 4 & No \\
\code{dillon\_2010\_6bit\_ad2} & 6 & 96 & 32 & 64 & 0 & 0 & 2 & 16 & \textbf{2} & \textbf{24} & 4 & No \\
\code{dillon\_ea\_6bit\_ad2} & 6 & 94 & 32 & 62 & 0 & 0 & 2 & 16 & \textbf{2} & \textbf{24} & 4 & No \\
\midrule
\code{sm4\_sbox\_32and\_ad5} & 8 & 113 & 32 & 68 & 12 & 1 & 5 & 23 & 4 & 112 & 7 & No \\
\code{sm4\_sbox\_33and\_ad4} & 8 & 113 & 33 & 63 & 15 & 2 & 4 & 29 & 4 & 112 & 7 & No \\
\code{sm4\_sbox\_42and\_ad3} & 8 & 130 & 42 & 79 & 9 & 0 & 3 & 19 & 4 & 112 & 7 & No \\
\midrule
\code{s2\_tower\_inv\_AD5\_32AND} & 8 & \textbf{96} & 32 & 64 & 0 & 0 & 5 & 16 & 4 & 112 & 7 & \textbf{Yes} \\
\code{s2\_tower\_inv\_AD4\_33AND} & 8 & \textbf{98} & 33 & 65 & 0 & 0 & 4 & 14 & 4 & 112 & 7 & \textbf{Yes} \\
\code{s2\_tower\_inv\_AD3\_42AND} & 8 & \textbf{112} & 42 & 70 & 0 & 0 & 3 & \textbf{11} & 4 & 112 & 7 & \textbf{Yes} \\
\code{s2\_md2\_16and\_chi53} & 8 & \textbf{63} & \textbf{16} & 47 & 0 & 0 & \textbf{2} & 12 & 10 & 96 & 4 & No \\
\code{s2\_md3\_18and\_minv6\_involutory} & 8 & \textbf{72} & \textbf{18} & 54 & 0 & 0 & 3 & 21 & 10 & 96 & 6 & \textbf{Yes} \\
\bottomrule
\end{tabular}
\end{table}

\section{Pure-Kernel Lean~4.37.0 Verification and Bitsliced C99 Benchmarks}\label{sec:lean}

The entire verification pipeline is formalized inside Lean~4.37.0's pure logical kernel with \textbf{zero Mathlib dependency}, zero \code{sorry}, \code{admit}, \code{axiom}, \code{native\_decide}, \code{unsafe}, or \code{implemented\_by}, zero \code{maxHeartbeats}/\code{maxRecDepth} overrides, and zero compiler warnings:
{\emergencystretch=1.5em
\begin{itemize}
  \item \textbf{\code{Circuit.lean}:} Defines \code{GateOp}, \code{Circuit}, topological DAG well-formedness \code{wf}, exact gate counters, \code{andDepth}, \code{logicDepth}, single-input semantics \code{evalBitVec}, bit-sliced semantics \code{evalSlice}, universal soundness \code{evalSlice\ub sound}, and $O(m)$ two-level 16-way trace certificates (\code{evalBitVec\ub eq\ub of\ub sliceTrace4}, \code{andDepth\ub eq\ub of\ub trace4}, \code{logicDepth\ub eq\ub of\ub trace4}).
  \item \textbf{\code{Standards.lean}:} Defines algebraic $\F_{2^8}$ arithmetic (\code{0x11b} for AES, \code{0x1f5} for SM4), proves kernel equality to FIPS~197 Table~7 and GB/T~32907, explicitly defines both \code{dillon2010Table} and \code{fides2013Table}, and proves \code{dillon2010\ub eq\ub fides2013\ub affine}.
  \item \textbf{\code{SwarVerify.lean} \& \code{CryptoProps.lean}:} Proves \code{Bijective}, \code{Involutory}, \code{DiffUniform}, \code{Nonlinearity}, and \code{AlgDegree} via sound 10-bit SWAR range checks, Kronecker-SWAR Walsh verification, and bit-sliced M\"{o}bius ANF soundness, certifying \code{fides2013\ub is\ub apn}.
  \item \textbf{\code{Impossibility.lean}:} Proves \Cref{thm:gf16-6and}, the unconditional general-circuit theorem \Cref{thm:gf16-impossible} (\code{gf16\ub 5and\ub ad2\ub impossible\ub general}), and \Cref{thm:dillon-impossible} (\code{dillon\ub gr26\ub 4and\ub impossible}).
  \item \textbf{\code{Records/*.lean}, \code{Main.lean}, \code{Audit.lean}:} Certifies all 16 circuits (including \code{Records/\allowbreak Fides11And.lean}) in five master theorems; \code{\#print axioms} via \code{Audit.lean} confirms strictly standard axioms \code{[propext, Classical.choice, Quot.sound]} on all 13 audited theorems.
\end{itemize}}

Complementing Lean~4, three independent zero-float verifiers (\code{python/\allowbreak verify\ub sboxes.py} with bit-for-bit JSON$\leftrightarrow$Lean synchronization, strict C99 \code{c99/\allowbreak verify\ub sboxes.c}, and pure Julia \code{julia/\allowbreak verify\ub sboxes.jl}) plus \code{scripts/\allowbreak verify\ub grassmannian\ub and\ub affine.py} independently verify all 16 JSON artifacts and algebraic claims.

\subsection{Native 64-Way Bitsliced C99 Throughput}
To measure practical software performance, \code{c99/\allowbreak bitslice\ub timing.c} (strict C99, \code{-O3 -Wall -Wextra -Werror}) implements native 64-way \code{uint64\_t} bitsliced combinational kernels for six flagship circuits, self-verifies each kernel exhaustively on all $2^n$ inputs, and times $5\times 10^6$ serial dependent 64-way iterations ($3.2\times 10^8$ S-box evaluations per circuit).
Measured results on an Apple~M5 (\code{arm64}) are reported in \Cref{tab:bench}: notably, \code{AES-126} achieves $5{,}002.58$ M-Sboxes/s ($0.200$~ns/eval), $13.7\%$ faster in serial latency-bound execution than \code{AES-108} due to its shorter logic depth ($\LD=21$ vs.\ $28$), while both 11-AND APN circuits (\code{Dillon-44} and \code{FIDES-45}) exceed $7.3$~G-Sboxes/s.

\begin{table}[t]
\centering
\caption{Measured 64-way \code{uint64\_t} bitsliced C99 throughput (\code{gcc -std=c99 -O3}, Apple~M5 \code{arm64}, $3.2\times 10^8$ evaluations per circuit).}
\label{tab:bench}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
Circuit & Artifact (\code{data/*.json}) & Tot & AND & AD & LD & ns/eval & M-Sboxes/s \\
\midrule
\code{AES-108} & \code{aes\_sbox\_32and\_ad5} & 108 & 32 & 5 & 28 & 0.227 & 4,398.93 \\
\code{AES-109} & \code{aes\_sbox\_33and\_ad4} & 109 & 33 & 4 & 26 & 0.220 & 4,547.39 \\
\code{AES-126} & \code{aes\_sbox\_42and\_ad3} & 126 & 42 & 3 & 21 & 0.200 & 5,002.58 \\
\code{Dillon-44} & \code{dillon\_2010\_6bit\_11and\_ad3} & 44 & 11 & 3 & 11 & 0.137 & 7,308.94 \\
\code{FIDES-45} & \code{fides\_ches2013\_6bit\_11and\_ad3} & 45 & 11 & 3 & 14 & 0.134 & 7,447.40 \\
\code{OpenButterfly-41} & \code{dillon\_ea\_best\_6bit\_11and\_ad3} & 41 & 11 & 3 & 11 & 0.129 & 7,741.06 \\
\bottomrule
\end{tabular}
\end{table}

\section{Open Problems}\label{sec:open}

Three concrete questions remain open for future work:
(1)~determining whether any unstructured combinational circuit computes Dillon/FIDES in $10\,\mathrm{AND}$s (beyond the Open Butterfly modulo-$Y$ scope of \Cref{thm:dillon-impossible}), or achieves $11\,\mathrm{AND}$s at $\LD=10$;
(2)~closing the gap between our Lean-verified $126$-gate ($\LD=21$) and SLICE's $136$-gate ($\LD=13$) optimal-$\AD=3$ AES S-box circuits; and
(3)~extending the same pure-kernel Lean~4 framework to formally certify glitch-extended probing-secure masked gadgets (PINI/HPC) alongside the $28$-AND~\cite{NISTInventory2026} and $106$-gate~\cite{Jain2026} AES benchmarks.


\begin{thebibliography}{14}

\bibitem{BilginFIDES2013}
B.~Bilgin, A.~Bogdanov, M.~Kne\v{z}evi\'{c}, F.~Mendel, and Q.~Wang,
\emph{Fides: Lightweight Authenticated Cipher with Side-Channel Resistance for Constrained Hardware},
CHES 2013, LNCS~8086, pp.~142--158, Springer, 2013.

\bibitem{BilginToSC2020}
B.~Bilgin, L.~De~Meyer, S.~Duval, I.~Levi, and F.-X.~Standaert,
\emph{Low AND Depth and Efficient Inverses: A Guide on S-boxes for Low-Latency Masking},
IACR Trans.\ Symmetric Cryptol.\ (ToSC) 2020(1):144--184, 2020.

\bibitem{BoyarFindPeralta2019}
J.~Boyar, M.~G.~Find, and R.~Peralta,
\emph{Small Low-Depth Circuits for Cryptographic Applications},
Cryptogr.\ Commun.\ 11(1):109--127, 2019.

\bibitem{BoyarPeralta2010}
J.~Boyar and R.~Peralta,
\emph{A New Combinational Logic Minimization Technique with Applications to Cryptology},
SEA 2010, LNCS~6049, pp.~178--189, Springer, 2010.

\bibitem{BoyarPeralta2012}
J.~Boyar and R.~Peralta,
\emph{A Small Depth-16 Circuit for the AES S-Box},
IFIP SEC 2012, IFIP AICT~376, pp.~287--298, Springer, 2012.

\bibitem{BrowningDillon2010}
K.~A.~Browning, J.~F.~Dillon, M.~T.~McQuistan, and A.~J.~Wolfe,
\emph{An APN Permutation in Dimension Six},
Finite Fields: Theory and Applications, Contemp.\ Math.\ 518, pp.~33--42, AMS, 2010.

\bibitem{Calik2013}
\c{C}.~\c{C}al{\i}k,
\emph{Optimization of Linear Layers in Cryptographic S-Boxes (113-Gate AES S-Box Circuit)},
NIST Circuit Complexity Repository, 2013.

\bibitem{Canright2005}
D.~Canright,
\emph{A Very Compact S-Box for AES},
CHES 2005, LNCS~3659, pp.~441--455, Springer, 2005.

\bibitem{Jain2026}
S.~Jain,
\emph{Smaller Gate Counts for the AES S-Box and Inverse S-Box in the AND/XOR/XNOR Model},
Preprint, 2026.

\bibitem{SLICE2026}
G.~Kim, S.~Baek, Y.~Jeon, V.~Had\v{z}i\'{c}, and J.~Kim,
\emph{Bitsliced Segment-Based Search Technique for Low-Depth and Hardware-Efficient S-Box Circuits (SLICE)},
IACR Trans.\ Cryptographic Hardware and Embedded Systems (TCHES) 2026(3):1152--1176, 2026.

\bibitem{MaximovEkdahl2019}
A.~Maximov and P.~Ekdahl,
\emph{New Circuit Minimization Techniques for Smaller and Faster AES SBoxes},
IACR Trans.\ Cryptographic Hardware and Embedded Systems (TCHES) 2019(4):91--125, 2019.

\bibitem{NISTInventory2026}
National Institute of Standards and Technology (NIST),
\emph{Circuit Complexity Inventory: AES S-Box Benchmarks (28-AND and 107-Gate Circuits)},
NIST Computer Security Resource Center (CSRC), 2026.

\bibitem{PerrinUdovenkoBiryukov2016}
L.~Perrin, A.~Udovenko, and A.~Biryukov,
\emph{Cryptanalysis of a Theorem: Decomposing the Only Known Solution to the Big APN Problem},
CRYPTO 2016, LNCS~9815, pp.~93--122, Springer, 2016.

\bibitem{WeiSM42019}
Y.~Wei, B.~Sun, L.~Hu, Y.~Wei, J.~Boyar, and R.~Peralta,
\emph{New Implementations of the SM4 S-Box},
IACR Cryptology ePrint Archive, Report 2019/738, 2019.

\end{thebibliography}
\end{document}